\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[width=154mm,height=233mm,headsep=6mm]{geometry}
\usepackage{amssymb,mathtools}
\usepackage{xcolor}
\definecolor{ink}{RGB}{21,63,100}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Locally finite automorphisms and derivations of a smooth affine fivefold},pdfauthor={}}

\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathbb A}
\newcommand{\Ga}{\mathbb G_a}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\g}{\mathfrak g}
\newcommand{\mm}{\mathfrak m}
\newcommand{\LF}{\mathrm{lf}}
\newcommand{\cl}[1]{\overline{#1}}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Der}{Der}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\diver}{div}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title[Locally finite automorphisms and derivations]{Locally finite automorphisms and derivations\\ of a smooth affine fivefold}
\date{}
\begin{document}
\begin{abstract}
We construct a principal open subset of complex affine five-space.
In the identity component $G$ of its automorphism group, the locally
finite elements generate a non-dense subgroup. A surjective character
of $G$ takes precisely the values $1$ and $-1$ on these elements.
The locally finite derivations of the coordinate ring generate the
kernel of its differential, an ideal of codimension one in $\Lie G$.
This answers two questions of Furter and Kraft in the negative.
The obstruction comes from three prescribed eigenvalues on the
cotangent spaces of a family of affine planes. We also compute the
regular characters of $G$ and prove simultaneous approximation over
finite subschemes of a three-dimensional base.
\end{abstract}
\maketitle

\section{Introduction}

Furter and Kraft ask whether the locally finite elements of a connected
ind-group generate it, or at least generate a dense subgroup
\cite[Question 9.2.4, p.~100]{FK}. They also ask whether the locally
finite derivations of a finitely generated algebra generate the Lie
algebra of its automorphism group \cite[Question 13.4.4, p.~131]{FK}.
Both questions have negative answers for a single smooth affine variety
over $\C$. We use the full identity component on the group side and
the tangent space to the reduced automorphism ind-group on the Lie side.

Here is the variety. In coordinates $r,x,y,z,w$ on $\A^5$, let
\begin{equation}\label{data}
\begin{aligned}
 h&=r(r-1)(r-2),&
 \ell_i(r)&=\prod_{\substack{0\le j\le 2\\j\ne i}}\frac{r-j}{i-j},
 &p&=\sum_{i=0}^2\ell_i(r)x^{i+1},\\
 F&=p y+h w,& g&=xF,
 &U&=(r-5)(r-6)(g-5)(g-6).
\end{aligned}
\end{equation}
Put
\[
 A=\C[r,x,y,z,w,U^{-1}],\qquad X=\Spec A,\qquad
 G=\Aut_{\C}(A)^\circ .
\]
Thus $X$ is a nonempty principal open set. We identify $\Aut(X)$
with $\Aut_{\C}(A)$ by inverse pullback and multiply ring maps by
composition. Overlines denote closure in the ind-topology.
Write $H$ for the subgroup generated by all connected algebraic
subgroups of $G$, and $K$ for the subgroup generated by all locally
finite elements \emph{in} $G$. In particular, $K$ includes every
finite-order element of $G$.

\begin{theorem}\label{main}
Every $\sigma\in G$ satisfies $\sigma(x)=\chi(\sigma)x$ for a
surjective ind-group character $\chi:G\to\Gm$. We have
\[
 \chi(\cl H)=\{1\},\qquad \chi(\cl K)=\{1,-1\},
 \qquad \cl H\subsetneq\cl K\subsetneq G.
\]
Both signs occur on individual locally finite elements.
In $\g=\Lie G=\Lie\Aut_{\C}(A)$ one has
\begin{equation}\label{codim}
 \big\langle\Der_{\LF}(A)\big\rangle_{\Lie}
 =\Lie\cl H=\Lie\cl K=\ker d\chi,\qquad
 \dim_{\C}(\g/\ker d\chi)=1 .
\end{equation}
Here $\Der_{\LF}(A)$ denotes the set of locally finite complex derivations.
\end{theorem}

The character admits a regular section through the identity.
Its derivative supplies the missing tangent direction. In
Section~\ref{applications} we compute the ind-regular functions
invariant under right multiplication by $H$ or $K$ and the entire
character group of $G$. Over every finite subscheme of
$\Spec\C[r,x,F,U^{-1}]$, elements of $H$ and $K$ realize all
restrictions of elements of $\ker\chi$ and $\ker(\chi^2)$, respectively.
Section~\ref{closure} explains the distinction between this approximation
property and ind-density. Section~\ref{sec:lean} describes the Lean
formalization and gives a link to the source code.

\section{Motivation and relation to earlier work}\label{motivation}

\subsection{Abstract generation and density}
An abstract obstruction to generation in the identity component
already follows from the surfaces of Blanc and Dubouloz. We give
the deduction since the distinction between the full group and its
identity component matters here.

For an affine ind-group $D$ let $K(D)$ be the subgroup generated by
its locally finite elements. Such an element has algebraic cyclic
closure \cite[Definition 9.2.1]{FK}, so $K(D)$ is also generated by
all algebraic subgroups, including disconnected ones.
Take the complex surface $S$ given by
\[
 yu=xP(x),\qquad vx=uQ(u),\qquad yv=P(x)Q(u),
\]
where $P(t)=(t-1)(t-2)$ and $Q(t)=(t-3)(t-4)(t-5)$.
The field is uncountable, each polynomial has at least two distinct
roots and $P(0)\ne0$. For $D=\Aut(S)$, Blanc and Dubouloz
\cite[preprint, Proposition 4.2.2(4), published version, Proposition
5.5(4)]{BD} show that $D/K(D)$ contains a free subgroup of
uncountable rank. See also \cite[Theorem 5.2]{KZsurvey}.

Lift a free basis to elements $s_i$ of $D$. Since $D^\circ$ has at most
countable index \cite[Proposition 2.2.1]{FK}, uncountably many lifts
lie in one coset of $D^\circ$. Fix one of these, $s_0$. The others
give elements $s_i s_0^{-1}\in D^\circ$ whose images still freely
generate in $D/K(D)$, as one sees by killing the basis element indexed
by $0$ in the free subgroup. Since $K(D^\circ)\subseteq D^\circ\cap K(D)$,
the same elements freely generate in $D^\circ/K(D^\circ)$.
This settles the generation part of the question. The abstract
quotient alone gives no test for membership in the ind-closure
and gives no comparison of tangent spaces.

\subsection{Why three specializations?}
The two units $r-5,r-6$ force the connected group to fix $r$.
The corresponding pair for $g$ forces it to preserve the product
$xF$. We can then measure the change of $x$ by a scalar $a$.
The exponents in $p$ prescribe three different powers of $a$ as
multipliers of $y$ at $r=0,1,2$. On an invariant family of planes
a semisimple action must accommodate all three multipliers in a
single two-dimensional representation. A curve of automorphisms
through the identity has more freedom. Two changes of basis depending
on $r$ allow us to prescribe the multipliers separately, producing
the section of $\chi$.

\subsection{Other generation problems}
For a subgroup generated by connected algebraic subgroups,
Kraft and Zaidenberg compare the Lie algebra generated by their
Lie algebras with the Lie algebra of the \emph{closure of that subgroup}
\cite[Question 1]{KZ}, \cite[Question 2.1]{KZsurvey}.
We obtain equality for $H$ and for a smaller subgroup generated
by additive groups, even though \eqref{codim} is a proper ideal in
the ambient Lie algebra. These calculations concern infinite-dimensional
Lie algebras. In the connected solvable case for quasi-affine varieties,
the results of Cantat, Kraft, Regeta and van Santen
\cite[Theorems A and D]{CKRS} give an increasing union of connected
algebraic subgroups, so the density obstruction cannot occur there.

The affine-space generation question in \cite[Question 9.13 and the
following discussion]{KZsurvey} concerns $\Aut(\A^n)$ for $n\ge3$.
Our $X$ has nonconstant units. For a polynomial ring the Lie question
has a positive answer by the proof of \cite[Proposition 15.7.2]{FK},
which uses the Lie algebras of the affine and triangular groups.
Affine derivations preserve the total-degree filtration. For each
triangular derivation one can successively assign positive integral
weights so that each variable has weight at least the weighted degree
of its image. The resulting filtration by finite-dimensional spaces proves local
finiteness in that case as well. Throughout, question numbers for
\cite{KZ,KZsurvey} refer to the indicated arXiv versions.

\newpage
\section{The character and its values on locally finite elements}
\label{character}

\subsection{Reduced stages}
Use the generating tuple $(r,x,y,z,w,U^{-1})$ of $A$ and let $V_m$
be the span of monomials of degree at most $m$ in this tuple.
The $m$th stage of $\Aut_{\C}(A)$ consists of pairs of tuples in
$V_m^6\times V_m^6$ defining mutually inverse endomorphisms.
The relation for $U^{-1}$ and the two composition conditions give
polynomial equations, by expansion in finite-dimensional subspaces
of $A$. We take the reduced closed subvariety at each stage.
The inclusions are closed embeddings. Inversion swaps the tuples,
and substitution is regular with bounded output degree on each
pair of stages. This realizes the structure of \cite[Section 13.2]{FK}.
A set is closed if its intersection with each stage is closed.
The identity component is open and closed and is the union of the
identity components of the stages \cite[Proposition 2.2.1]{FK}.
Closed subgroups always carry the induced reduced stages.

An element is locally finite exactly when all its integral powers
lie in one stage. Indeed, such a stage contains the cyclic closure,
which is then an affine algebraic group. Conversely an algebraic
subgroup lies in a stage. Equivalently the orbit of every element of
$A$ under the powers spans a finite-dimensional space, as is seen by
testing on the generating tuple and then taking products. In
particular $H\subseteq K$. Both are normal, as are their closures
by continuity of inversion, translations and conjugations.

\begin{lemma}\label{units}
For $\sigma\in G$ there is a scalar $a\in\C^\times$ such that
\begin{equation}\label{scales}
 \sigma(r)=r,\qquad \sigma(g)=g,\qquad
 \sigma(x)=a x,\qquad \sigma(F)=a^{-1}F .
\end{equation}
Both $\chi(\sigma)=a$ and the full Jacobian determinant $J(\sigma)$
in coordinates $r,x,y,z,w$ are ind-regular characters of $G$.
\end{lemma}
\begin{proof}
For a fixed unit $v\in A^\times$, the images of $v$ and $v^{-1}$
on any stage can be written with a common denominator $U^N$.
Their polynomial numerators multiply to $U^{2N}$. Unique
factorization in the polynomial ring leaves only finitely many
possibilities up to scalars. Membership in each resulting line
is closed on this stage, since evaluation is regular. As zero is
excluded, it is also open. Thus the condition $\sigma(v)\in\C v$
is open and closed on the ind-group and holds on $G$.
For $v=r-5,r-6$ the difference of the two units is $1$, forcing
both scalars to equal $1$. The same argument applies to $g-5,g-6$.

Now the numerators for $\sigma(x),\sigma(F)$ multiply to $gU^{2N}$,
after increasing $N$ if necessary. The same argument with finitely many lines
gives \eqref{scales}. Extracting the coefficient along
$\C x$ for $\sigma$ and $\sigma^{-1}$ gives regular functions
$a,a^{-1}$ on each stage. Composition multiplies these scalars.

By the chain rule $J(\sigma\rho)=J(\sigma)\,\sigma(J(\rho))$,
so $J(\sigma)$ is a unit with inverse
$\sigma(J(\sigma^{-1}))$. Both expressions vary regularly in
finite-dimensional spaces on each stage by linearity of differentiation
and boundedness of substitution. Applying the line argument
to this pair of inverse units gives $J(\sigma)\in\C^\times$ on $G$,
by its value at the identity. The chain rule now proves the claim.
\end{proof}

\subsection{Two restrictions}
Write primes for images under $\sigma$ and put
$R=\C[r,1/((r-5)(r-6))]$. First work modulo $x$.
Here $g=0$, $p=0$, and $A/(x)=R[y,z,w]$. We have
$h w'=a^{-1}h w$, so cancellation gives $w'=a^{-1}w$ in this
domain. Applying this also to the inverse shows that $(x,w)$
is stable. Thus $G$ acts on
\begin{equation}\label{planes}
 A/(x,w)=R[y,z]
\end{equation}
over $R$. The locus $x=F=0$ would have extra points over $h=0$.

Independently, reduce \eqref{scales} modulo $r-i$ in $A$, where
$i=0,1,2$. The resulting ring is the localization of $\C[x,y,z,w]$
at $(x^{i+2}y-5)(x^{i+2}y-6)$. Here
$(a x)^{i+1}y'=a^{-1}x^{i+1}y$. In this domain cancel $x^{i+1}$ \emph{before} passing to the plane $x=w=0$.
On the fiber of \eqref{planes} over $i$ this gives
\begin{equation}\label{weights}
 y'=a^{-i-2}y .
\end{equation}
The two cancellations require different orders of restriction.

\begin{proposition}\label{upper}
If $\sigma\in G$ is locally finite, then $\chi(\sigma)^2=1$.
\end{proposition}
\begin{proof}
The cyclic closure of $\sigma$ is the product of a diagonalizable
group $Q$ and a unipotent group which is trivial or isomorphic to
$\Ga$ \cite[Section 9.2, p.~100]{FK}. Here $Q$ is a torus times a
finite cyclic group, possibly with either factor trivial.
A character kills the unipotent factor, so the semisimple part
$s\in Q$ of $\sigma$ still has multiplier $a=\chi(\sigma)$.

The action of $Q$ descends to the planes \eqref{planes} as an
algebraic action over $C=\Spec R$. Indeed, the equations for
stability of the ideal and invariance of $r$ hold at all closed points
of the reduced group $Q$, hence hold in its coordinate ring.
The curve $C$ is smooth, affine and factorial, since $R$ is a
localization of $\C[r]$. The diagonalizable group $Q$ is reductive
over $\C$, including when it is finite. By the simultaneous
linearization theorem of Kraft and Russell
\cite[Theorem 3.2, p.~785, or Theorem 4 of the preprint]{KR}, the family is equivariantly
isomorphic to the product of $C$ with one two-dimensional
representation. In particular the origins in that model give fixed
points with the same fiber cotangent representation. Even an
isomorphism of the two products without a specified base map must
carry fibers to fibers, since the unit $r-5$ and its counterpart
under the inverse are independent of the plane variables.

Use the action of the ring map $s$ on each fiber cotangent space
$\mm_P/\mm_P^2$ at the chosen fixed point $P$. With our convention
this is pullback by the point map for $s^{-1}$. The class of
$y-y(P)$ is nonzero because $y$ is a plane coordinate.
By \eqref{weights} and fixedness of $P$, this class has eigenvalue
$a^{-i-2}$ over $r=i$, even if $y(P)\ne0$. Thus
\[
 a^{-2},\qquad a^{-3},\qquad a^{-4}
\]
are roots of the same quadratic characteristic polynomial. Equality
of adjacent entries gives $a=1$, and equality of the outer entries
gives $a^2=1$. See Appendix~\ref{alternative} for a second proof.
\end{proof}

\subsection{A section and an involution}
Let $E_{ij}(v)=I+v e_{ij}$ for the matrix unit $e_{ij}$, and put
\[
 S(v)=E_{12}(v)E_{21}(-v)E_{12}(v),\qquad
 W(v;b,c)=S(v)\diag(b,c)S(v)^{-1}.
\]
Since $S(0)=I$ and $S(1)=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$,
the two specializations of $W$ give $\diag(b,c)$ and $\diag(c,b)$.
For a Laurent parameter $u$ define
\begin{equation}\label{matrix}
 T(r,u)=W(\ell_1+\ell_2;u^{-2},u^{-4})\, W(\ell_1;1,u).
\end{equation}
At $r=0,1,2$ the first diagonal entries of the first factor are
$u^{-2},u^{-4},u^{-4}$, and those of the second are $1,u,1$.
Thus $T(i,u)$ is diagonal with first entry $u^{-i-2}$.
Also $\det T=u^{-5}$ and $T(r,1)=I$.

Define $s(u)$ by the following coordinate formulas, with $r'=r$,
\begin{equation}\label{section}
\begin{aligned}
 x'&=ux,& \binom{y'}{z'}&=T(r,u)\binom{y}{z},\\
 w'&=u^{-1}w+q_u,&
 q_u&=\frac{u^{-1}p(r,x)y-p(r,ux)y'}{h}.
\end{aligned}
\end{equation}
For each $i$ the numerator specializes to
$u^{-1}x^{i+1}y-(ux)^{i+1}u^{-i-2}y=0$.
The three factors of $h$ are pairwise comaximal, so $q_u$ is a
polynomial in $r,x,y,z$ with Laurent coefficients in $u$.
The inverse recovers the old coordinates by
\[
 r=r',\qquad x=u^{-1}x',\qquad
 \binom{y}{z}=T(r',u)^{-1}\binom{y'}{z'},\qquad
 w=u\big(w'-q_u(r,x,y,z)\big).
\]
These are again Laurent formulas. Since $F'=u^{-1}F$, both
maps preserve $U$ and extend to $A$. The pair of tuples belongs
to one bounded stage for all $u\in\C^\times$. Hence $s$ is a
regular map into $G$ with $s(1)=1$, $\chi(s(u))=u$ and
$J(s(u))=u^{-5}$ by the block triangular Jacobian.

At $u=-1$ the first factor of \eqref{matrix} is the identity
and the second is conjugate to $\diag(1,-1)$. Therefore
$\tau=s(-1)$ squares to the identity on $r,x,y,z,F$, and also on
$w$ by cancellation in $hw=F-py$. Since $\tau(x)=-x$, it has
order exactly two. In particular $\tau^{-1}=\tau\in K$.

Proposition~\ref{upper} places $K$ in $\ker(\chi^2)$.
Each connected algebraic subgroup has connected image in
$\{1,-1\}$, so $H\subseteq\ker\chi$. Both kernels are closed,
and $\tau$ realizes the second sign. Surjectivity of $\chi$ proves
both strict inclusions in Theorem~\ref{main}. No regular section of $\chi$ can
be a homomorphism, since its image would then lie in $H$. The character $\chi^2$ induces a surjection
$G/\cl K\to\C^\times$ of abstract groups.

\section{The codimension-one ideal}\label{lie}

We use the Lie algebra of the ind-group on the reduced stages
described in Section~\ref{character}. For $G_m$ the intersection of
$G$ with the $m$th stage, evaluation on $A$ gives
\[
 \g=T_1G=\varinjlim_m T_1G_m\ \lhook\joinrel\longrightarrow\
 \Der_{\C}(A),\qquad
 \delta(f)=d_1\big(\sigma\mapsto\sigma(f)\big)(\delta).
\]
Here we use \cite[Section 1.9, Theorem 2.1.4 and Proposition 13.3.1]{FK}.
The product rule follows by differentiating multiplication in $A$,
and the inverse tuple has differential opposite to the forward one,
giving injectivity. The ring convention gives the usual commutator
bracket. In particular differentiating \eqref{scales} and the
Jacobian on these reduced stages gives, for every $\delta\in\g$,
\begin{equation}\label{differentiate}
 \delta r=0,\qquad \delta x=d\chi(\delta)x,\qquad
 \delta F=-d\chi(\delta)F,\qquad
 \diver\delta=dJ(\delta)\in\C .
\end{equation}
Indeed the coefficient of $\epsilon$ in the determinant of the
Jacobian of $\id+\epsilon\delta$ modulo $\epsilon^2$ is
$\sum_v\partial_v(\delta v)$ for $v=r,x,y,z,w$.
These are necessary conditions on genuine tangent vectors.
For instance $\partial_r$ extends to $A$ but cannot be in $\g$.

A derivation is locally finite if each $f\in A$ lies in a
finite-dimensional stable vector space. By \cite[Proposition 13.4.1]{FK}
every such derivation lies in the Lie algebra of a connected
commutative algebraic subgroup of $\Aut_{\C}(A)$. Conversely, the
Lie algebra of any algebraic subgroup acts locally finitely on $A$
by rationality of the representation. Thus the Lie algebra generated
by the locally finite derivations is precisely the one generated by
the Lie algebras of the connected algebraic subgroups. It follows that
\begin{equation}\label{chain}
 \langle\Der_{\LF}(A)\rangle_{\Lie}
 \subseteq\Lie\cl H\subseteq\Lie\cl K\subseteq\ker d\chi ,
\end{equation}
where the last inclusion uses $d(\chi^2)=2d\chi$ at the identity.

\subsection{Explicit one-parameter subgroups}
Set
\[
 B=\C[r,x,F,U^{-1}],\quad A_0=\C[r,x,y,w,U^{-1}],
 \qquad A=A_0[z].
\]
After inverting $h$, the variable $F$ replaces $w$, so $r,x,F$
are algebraically independent. In particular
\begin{equation}\label{relative}
 A\simeq B[y,w,z]/(py+hw-F).
\end{equation}
Consider the commuting locally nilpotent derivations
\[
 D=h\partial_y-p\partial_w,\qquad E=\partial_z .
\]
They kill $B$, in particular the denominator $U$. For $q\in B[z]$
and $b\in A_0$, the derivations $qD,bE$ are locally nilpotent
since $Dq=Eb=0$. Let $L$ be generated by the additive subgroups
\begin{equation}\label{shears}
 \exp(tqD)\colon (y,w)\mapsto(y+t hq,w-tpq),
 \qquad
 \exp(tbE)\colon z\mapsto z+tb
\end{equation}
with other coordinates fixed. Both maps have inverse given by $-t$,
and their Jacobians equal one, either by direct computation or because
$J$ is trivial on $\Ga$. We also use the torus $Z(c)$ given by
$z\mapsto cz$ with the remaining variables fixed. Its derivative
is $zE$ and $J(Z(c))=c$. Put
\[
 M=\ker(\chi,J),\qquad N=\ker\chi .
\]
Then $L\subseteq H\cap M$ and $Z(\Gm)\subseteq H\cap N$.

\begin{remark}
The fields $z^jD$ for $j\ge0$ are linearly independent. Also, on
the fiber $r=3$, $x=F=0$ with coordinates $y,z$, the choices
$q=z/h(3)$ and $b=y$ give the two elementary matrix subgroups.
They generate $\SL_2(\C)$ on this fiber, so $L$ is not solvable.
\end{remark}

\begin{proposition}\label{small}
The Lie algebra generated by $qD,bE$ in \eqref{shears} satisfies
\[
 \langle qD,bE\mid q\in B[z],\ b\in A_0\rangle_{\Lie}
 =\Lie\cl L=\Lie M=\ker d\chi\cap\ker dJ .
\]
\end{proposition}
\begin{proof}
The inclusions from left to right follow from the subgroups just
constructed. By \eqref{differentiate}, every element of the rightmost
space kills $B$ and has zero divergence. We prove that \emph{any}
derivation $\delta$ of $A$ with these two properties is a sum of
the indicated generators and their brackets.

Since $\delta F=0$ and $\delta$ kills $r,x$, we have $p\delta y+h\delta w=0$.
The factors $r-i$ of $h$ do not divide $p$, since $p(i,x)=x^{i+1}$.
Coprimality persists in the localized unique factorization domain $A$.
Consequently there are $f,k\in A$ with
\[
 \delta=fD+kE,\qquad 0=\diver\delta=Df+Ek .
\]
Here the divergence formula uses the independence of $h,p$ from
$y,w,z$. Integrate $f$ in $z$ to obtain $Q\in A_0[z]$ with $EQ=f$.
Since $D$ commutes with $E$, we have $E(k+DQ)=0$. Hence
\[
 \delta=X_Q+(k+DQ)E,\qquad
 X_Q=(EQ)D-(DQ)E,\qquad k+DQ\in A_0 .
\]
For every monomial $b z^j$ of $Q$ one has
\begin{equation}\label{commutator}
 [bE,z^jD]=b E(z^j)D-z^j(Db)E=X_{b z^j}.
\end{equation}
Both entries of this bracket are infinitesimal generators in
\eqref{shears}. Summing proves the reverse inclusion.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
For $\delta\in\ker d\chi$ subtract $dJ(\delta)zE$.
The difference belongs to the intersection in Proposition~\ref{small}.
As $zE$ is locally finite, this reverses \eqref{chain}.
Since $\cl H\subseteq N\subseteq\ker(\chi^2)$, we also have
\[
 \ker d\chi=\Lie\cl H\subseteq\Lie N
 \subseteq\Lie\ker(\chi^2)\subseteq\ker d\chi .
\]
Thus the tangent spaces of both reduced kernels equal $\ker d\chi$.
Although $\Lie\cl K=\Lie N$, the involution $\tau$ belongs to
$\cl K\setminus N$.

Finally the Laurent family \eqref{section} gives the actual vector
$\eta=ds_1(\partial_u)\in T_1G$ with $\eta x=x$.
Thus $d\chi(\eta)=1$ and $\g=\ker d\chi\oplus\C\eta$ as vector
spaces. In particular the ideal in \eqref{codim} has codimension one.
\end{proof}

\begin{corollary}\label{description}
A derivation $\delta$ of $A$ belongs to $\g$ if and only if
\[
 \delta r=0,\qquad \delta x=a x,\qquad
 \delta F=-aF,\qquad \diver\delta=b
 \quad\text{for some }a,b\in\C .
\]
\end{corollary}
\begin{proof}
Necessity is \eqref{differentiate}. Conversely
$\delta-a\eta-(b+5a)zE$ kills $B$ and has zero divergence since
$J(s(u))=u^{-5}$. The decomposition ending in \eqref{commutator}
applies to any derivation with these two properties. Thus the
difference belongs to $\Lie\cl L$, which proves sufficiency.
\end{proof}

\section{Applications}\label{applications}

\subsection{Regular functions and characters}
Let $\mathcal O(G)$ be the ring of compatible regular functions on the
reduced stages, and use superscripts for invariance under right
translations. A character will always mean an ind-group morphism
to $\Gm$.

\begin{theorem}\label{invariants}
The right invariant rings are
\[
 \mathcal O(G)^L=\C[\chi^{\pm1},J^{\pm1}],\qquad
 \mathcal O(G)^H=\C[\chi^{\pm1}],\qquad
 \mathcal O(G)^K=\C[\chi^{\pm2}].
\]
Every character of $G$ has a unique expression $\chi^m J^n$ with
$m,n\in\mathbb Z$.
\end{theorem}
\begin{proof}
Write $\pi=(\chi,J)$. By \eqref{section} the map
\[
 v(u,c)= Z(cu^5)s(u)
\]
is a regular section of $\pi:G\to\Gm^2$ with $v(1,1)=1$.
We obtain an isomorphism of ind-varieties
\[
 G\xrightarrow{\ \sim\ }M\times\Gm^2,\qquad
 \sigma\longmapsto\big(\sigma v(\pi(\sigma))^{-1},\pi(\sigma)\big),
\]
with inverse $(m,t)\mapsto mv(t)$. Projection to $M$ proves that
$M$ is connected. The same argument with $s$ gives connectedness
of $N$. Hence $N$ and $N\tau$ are the two connected components
of $\ker(\chi^2)$, each open and closed in that kernel.

Let $\varphi\in\mathcal O(G)^L$. For each $g_0\in G$ the function
$m\mapsto\varphi(g_0m)$ is constant on $\cl L$ by closedness of
the level set. At $1$ its differential therefore kills $\Lie\cl L
=\Lie M$. Replacing $g_0$ by $g_0m_0$ and using left translation
by $m_0\in M$ gives zero differential everywhere on $M$.
On each irreducible component of each reduced stage of $M$ this
forces constancy. Indeed the differential on the smooth locus is zero,
so the rational differential vanishes, and in characteristic zero the
constant field here is $\C$. The constants agree on intersecting
components. The identity components of the stages exhaust $M$ by
\cite[Proposition 2.2.1]{FK}, proving constancy on $M$.

It follows that $\varphi=(\varphi\circ v)\circ\pi$, giving the first
ring since $\pi$ kills $L$. A character and its inverse are trivial on
all the additive subgroups in \eqref{shears}. Thus a character is a
unit of this Laurent ring, with value $1$ at the identity.
Surjectivity of $\pi$ gives uniqueness of its exponents.
Right translation by $Z(c)$ scales $J$ arbitrarily and fixes $\chi$.
This leaves only Laurent polynomials in $\chi$, all of which are
$H$-invariant. Right translation by $\tau$ then sends $\chi$ to
$-\chi$, leaving exactly the Laurent polynomials in $\chi^2$,
which are $K$-invariant.
\end{proof}

\subsection{Approximation over finite subschemes}
For an ideal $I\subseteq B$, write $\lambda\equiv\sigma\bmod IA$
if $\lambda(a)-\sigma(a)\in IA$ for every $a\in A$. The next
result concerns the entire inverse image in $X$ of a finite
subscheme of $\Spec B$. Its coordinate ring need not be finite
dimensional.

\begin{theorem}\label{approx}
Let $I\subseteq B$ be an ideal of finite codimension over $\C$.
For every $\sigma\in M$ there exists $\lambda\in L$ such that
$\lambda\equiv\sigma\bmod IA$.
\end{theorem}
\begin{proof}
All maps in $M$ fix $B$ pointwise. Assume $I\ne B$, the other case
being trivial. Since $B/I$ is Artinian, a
product of powers of finitely many distinct maximal ideals is
contained in $I$. It suffices to treat one power $\mm^n$ at a time.
Indeed, expand each word into shears \eqref{shears}, including the
factors used for conjugation. Multiply every shear coefficient
by an element of $B$ congruent to $1$ modulo the chosen power and
$0$ modulo the others. The Chinese remainder theorem provides such
elements. The modified words act independently and their product
satisfies all the congruences.

\smallskip
\noindent\emph{Plane fibers.}
Suppose $h$ or $p$ is a unit in $R_n=B/\mm^n$.
By \eqref{relative}, $A/\mm^n A=R_n[t,z]$, with
$t=y/h$ if $h$ is a unit and $t=-w/p$ otherwise.
In each chart $D=\partial_t$. The change from $r,x,y,z,w$ to
$r,x,F,t,z$ has constant Jacobian $\pm1$, by the two-by-two
determinant for $(y,w)\mapsto(F,t)$. Since $M$ fixes $r,x,F$,
the relative Jacobian in $t,z$ is one before reduction on this chart,
and hence over $R_n$. All shears in either variable lift to $L$.
Indeed $B[z]\to R_n[z]$ and $A_0\to R_n[t]$ are surjective,
as the inverses of the required units in $R_n$ lift to $B$.

The ring $R_n$ is an Artinian $\mathbb Q$-algebra. Over such a ring,
every polynomial automorphism in two variables with Jacobian
determinant one is a product of elementary shears in those two
variables, by Berson, van den Essen and Wright
\cite[preprint, Theorem 4.3]{BEW}. See also Berson
\cite[preprint, Section 3, Theorem 3.5]{Berson} for a proof by
successive corrections over square-zero ideals. Lifting the individual
shears as above proves the assertion on this chart.

\smallskip
\noindent\emph{Fibers of larger dimension.}
If $h,p\in\mm$, then $r=i,x=0$ at the base point. When $F\notin\mm$,
the relation $F=py+hw$ makes a unit nilpotent modulo $\mm^n A$,
so the quotient is zero. Otherwise
\[
 \mm=(r-i,x,F),\qquad P=\mm A=(r-i,x)A,\qquad
 A/P=\C[y,w,z].
\]
Here $D(P^j)\subseteq P^{j+1}$ and $E(P^j)\subseteq P^j$ for
$j\ge0$, since $h,p\in P$ and both derivations kill $r,x$.

For any residual map in $M$, coprimality as in
Proposition~\ref{small} gives a unique pair $f,k\in A$ such that
\begin{equation}\label{residual}
 y'=y+hf,\qquad w'=w-pf,\qquad z'=z+k .
\end{equation}
With gradients taken in $y,w,z$ and written as rows, the Jacobian
matrix in these three variables is
\[
 I_3+(h,-p,0)^t\nabla f+(0,0,1)^t\nabla k .
\]
Since $r,x$ are fixed, expansion of the determinant gives
\begin{equation}\label{det}
 (1+Df)(1+Ek)-(Ef)Dk=1 .
\end{equation}
In particular $Ek\in P$. The residue of $k$ is independent of $z$,
so a translation in $z$ with coefficient in $A_0$ gives $k\in P$.

We now improve the pair of conditions
\begin{equation}\label{induct}
 f\in P^j,\qquad k\in P^{j+1}
\end{equation}
to the same conditions with $j$ replaced by $j+1$, starting at $j=0$.
Every map satisfying \eqref{induct} is the identity modulo $P^{j+1}$.
The class of $f$ modulo $P^{j+1}$ adds under composition of such maps.
Indeed for two maps $\alpha,\beta$ the coefficient in
\eqref{residual} for $\alpha\beta$ is $f_\alpha+\alpha(f_\beta)$,
since $\alpha$ fixes $h,p$. The analogous rule holds for $k$.
The conditions are also preserved by inversion, since $P$ is stable.

Modulo $P^{j+1}$, $f$ is a sum of terms
\[
 c\,b(y,w)z^d,\qquad c=(r-i)^a x^{j-a},\quad
 0\le a\le j,\quad b\in\C[y,w],\quad d\ge0.
\]
To obtain one such term, set $m=d+1$ and use
$T_s=\exp(s b E)$ for $s\in\C$. For $\gamma\in\C$ the conjugate
\[
 T_s\exp(\gamma c z^m D)T_s^{-1}\in L
\]
has coefficient $f=\gamma c(z+s b)^m$ exactly, by applying the
three ring maps to $y,w$. Its change in $z$ is
$s(b(y,w)-b(y+hf,w-pf))\in P^{j+1}$.
The coefficient of $s$ in $(z+s b)^m$ is $m b z^d$.
Interpolate at $m+1$ distinct values of $s$ and absorb the scalar
weights, including $1/m$, into $\gamma$. Additivity of the class
of $f$ now realizes the desired sum. Removing it gives
$f\in P^{j+1}$ while keeping $k\in P^{j+1}$.

Equation~\eqref{det} then implies $Ek\in P^{j+2}$, because both
$Df$ and $Dk$ lie in $P^{j+2}$. As $P$ is extended from $A_0$
in $A_0[z]$, one has $k\equiv k|_{z=0}\bmod P^{j+2}$ by
characteristic zero. Composing on the left with translation by
$-k_0$ in $z$, where $k_0=k|_{z=0}$, replaces $k$ by
$k(z-k_0)-k_0\in P^{j+2}$. The new coefficient $f(z-k_0)$
still belongs to $P^{j+1}$ since the translation preserves $P$.
This proves the induction.
After finitely many steps the residual map is the identity modulo
$P^n=\mm^n A$. All corrections belong to $L$, as required.
\end{proof}

\begin{corollary}\label{jets}
For $I$ as in Theorem~\ref{approx}, each element of $N$ agrees
modulo $IA$ with an element of $H$, and each element of $\ker(\chi^2)$
agrees modulo $IA$ with an element of $K$. In particular such
agreement holds to any prescribed finite orders at any finite set
of closed points of $X$.
\end{corollary}
\begin{proof}
For $\nu\in N$, first remove its determinant by writing
$\nu=\mu Z(J(\nu))$ with $\mu\in M$. Apply the theorem to $\mu$
and restore the same right factor. If $\chi(\sigma)=-1$, write
$\sigma=\nu\tau$ with $\nu\in N$. Agreement on every element of
$A$ for $\nu$ gives agreement for $\sigma$ by evaluation on
$\tau(a)$ for each $a\in A$. Since $\tau$ acts on $B$ by changing
the signs of $x,F$, in general we are matching isomorphisms
\[
 A/\tau^{-1}(I)A\ \longrightarrow\ A/IA .
\]
These are automorphisms of the same quotient when $I$ is stable
under $\tau$. Finally for maximal ideals $\mathfrak n_i$ of $A$
and orders $d_i\ge0$, take
$I=\bigcap_i(\mathfrak n_i\cap B)^{d_i+1}$.
This has finite codimension and $IA\subseteq\bigcap_i\mathfrak n_i^{d_i+1}$.
\end{proof}

\section{Congruence closure and ind-closure}\label{closure}

Endow $G$ with the congruence topology in which a basic neighborhood
of $\sigma$ consists of all $\rho\equiv\sigma\bmod IA$, for an ideal
$I\subseteq B$ of finite codimension. Finite intersections of ideals
give common refinements. Right composition preserves each congruence.
Left composition by $g\in G$ takes the congruence for $I$ to that
for $g(I)$ since $g(B)=B$. In particular, to match a product $g\rho$
modulo $IA$ it suffices to match $g$ modulo $IA$ and $\rho$ modulo
$g^{-1}(I)A$. If $g'\equiv g\bmod g(I)A$, then $g^{-1}g'$ agrees
with the identity modulo $IA$. Composing on the right by $(g')^{-1}$
shows that $(g')^{-1}\equiv g^{-1}\bmod IA$. This gives a group
topology. We denote its closure operator by $\operatorname{cl}_{\rm cong}$.

\begin{proposition}\label{cong}
In the congruence topology one has
\[
 \operatorname{cl}_{\rm cong} L=M,\qquad
 \operatorname{cl}_{\rm cong} H=N,\qquad
 \operatorname{cl}_{\rm cong} K=\ker(\chi^2).
\]
\end{proposition}
\begin{proof}
Theorem~\ref{approx} and Corollary~\ref{jets} give the inclusions
from right to left. For the converse, let $\mm_*=(r-3,x-1,F)$
in $B$ and take the point $P_*=(3,1,0,0,0)$ of $X$ above it.
Agreement modulo $\mm_*^2 A$ implies agreement of all coordinate
values and first derivatives at $P_*$, since $\mm_*^2 A$ lies in
the square of the maximal ideal of $P_*$. The value of the image
of $x$ there is $\chi$, and the determinant of the first derivatives
there is $J$. Both characters are therefore locally constant in this
topology. Their level sets are closed, giving the other inclusions.
\end{proof}

In fact, a uniform bound on the degrees of the approximants would
already force exact agreement. Fix $\sigma\in G$ and suppose that for
every $n$ an approximant $\lambda_n\equiv\sigma\bmod\mm_*^n A$
can be chosen in a common stage. All differences of images of the
six generators lie in a fixed finite-dimensional space $V\subset A$.
The intersection $\bigcap_n\mm_*^n A$ is zero by the Krull
intersection theorem in $\mathcal O_{X,P_*}$ and injectivity of
$A\to\mathcal O_{X,P_*}$. Thus the descending sequence
$V\cap\mm_*^n A$ eventually vanishes and $\lambda_n=\sigma$
for all sufficiently large $n$.

\subsection{A comparison in affine three-space}
The following example illustrates why the three tests used here
can all miss a proper ind-closed subgroup. Consider
\[
 Q=\Aut_{\C[z]}\C[z][x,y],\qquad Q_t=Q\cap\operatorname{Tame}(\A^3),
\]
where the tame group is generated by affine and elementary polynomial
automorphisms. By Furter and Kraft \cite[Theorem 17.3.1]{FK},
$Q$ is connected, $Q_t$ is a proper ind-closed subgroup and
$\Lie Q_t=\Lie Q$. We claim that
\[
 \mathcal O(Q)^{Q_t}=\C,\qquad
 \operatorname{cl}_{\rm cong} Q_t=Q,
\]
where congruences now use finite-codimensional ideals of $\C[z]$.

Indeed, a right $Q_t$-invariant regular function has zero differential
along each left translate of $Q_t$, hence everywhere on $Q$ by
the Lie algebra equality. Connectedness gives constancy as in
Theorem~\ref{invariants}. For the second assertion, the relative
Jacobian in $x,y$ of an element of $Q$ equals its full Jacobian
and is a nonzero constant. A constant diagonal map normalizes it
to one. Reduce modulo a proper finite-codimensional ideal
$I\subset\C[z]$. Over the Artinian $\mathbb Q$-algebra $\C[z]/I$,
the normalized map factors into elementary shears
\cite[preprint, Theorem 4.3]{BEW}. Each shear lifts to a three-variable
elementary automorphism fixing $z$. Restoring the diagonal factor
therefore gives a member of $Q_t$ with the prescribed reduction.

\subsection{Open questions for the fivefold}
For the ind-topology we leave open the equalities
\[
 \cl H\stackrel{?}{=}\ker\chi,\qquad
 \cl K\stackrel{?}{=}\ker(\chi^2).
\]
The first would imply the second by the involution $\tau$.
The comparison above concerns general subgroups. Whether the
additional structure of $H$ and $K$, in particular their normality
in $G$, forces either equality remains to be determined.

\section{Formal verification in Lean}\label{sec:lean}

We formalized both the group and Lie algebra assertions of
Theorem~\ref{main} in Lean~4. The formalization also covers
Lemma~\ref{units}, Propositions~\ref{upper} and~\ref{small},
Corollary~\ref{description}, Theorems~\ref{invariants} and~\ref{approx},
Corollary~\ref{jets}, and Proposition~\ref{cong}. In the last result
the closure is taken in the congruence topology. The two questions
about ind-closure in Section~\ref{closure} remain open.

The formal proof of Proposition~\ref{upper} follows a variant of
Appendix~\ref{alternative}. It uses a finite-order action to compare
the characteristic polynomials at the three special fibers.
The library also proves, independently, the special case of
simultaneous linearization used in the proof in Section~3.
For Theorem~\ref{approx}, it proves that over a commutative
Artinian $\mathbb Q$-algebra every polynomial automorphism of the
plane with Jacobian determinant one is a product of shears.

The source code, a correspondence between the results above and
their Lean declarations, and instructions for checking the proofs
are available at
\begin{center}
\url{https://github.com/satoof2/automorphism-fivefold}
\end{center}

\appendix
\section{Comparing spectra by lifting fixed points}\label{alternative}

Here is a proof of Proposition~\ref{upper} independent of simultaneous
linearization. In the diagonalizable group $Q$ of that proof, torsion
points are dense on every component, since roots of unity are dense
in each torus coordinate. It suffices to show $\chi^2=1$ on these
points, as the unipotent factor has trivial character.

Over any field of characteristic zero a finite-order plane automorphism
has a rational fixed point, and its differential has the same
characteristic polynomial at all fixed points, even after field
extension. In the Jung--van der Kulk amalgamated product
\cite[p.~4]{KKP}, choose a conjugate of minimal reduced length.
If its length were at least two, its ends would lie in different
factors, since otherwise a cyclic shift would shorten it. Its powers
would then have unbounded length. Thus it is affine or triangular. In the affine case take the
barycenter of an orbit. In the triangular case first average in the
second coordinate, then on the invariant line over that fixed value.
The differential is constant in the affine case and has constant
diagonal in the triangular case. Conjugation preserves the characteristic
polynomial at corresponding fixed points.

Take a torsion point and let $f$ be the plane family whose pullback
is the corresponding ring map on \eqref{planes}, with $f^n=1$.
At $r=i+t$ lift a fixed point over $i$ to $\C[[t]]$.
Indeed, the lifts of a fixed point modulo $t^m$ to points modulo
$t^{m+1}$ form an affine plane. For $m\ge1$ the ideal of the extension
has square zero, so Taylor expansion makes $f$ affine on this plane.
Averaging an orbit gives a fixed lift at every step.

At the resulting formal point the fiber differential has $n$th
power one. Over $\C((t))$ its eigenvalues are complex roots of unity,
so its characteristic polynomial has constant coefficients and
specializes unchanged. By the fixed-point comparison over $\C(r)$,
this is the image of the generic characteristic polynomial under
$r\mapsto i+t$. Each such embedding is injective and fixes $\C$,
so the three specializations give the same polynomial.
Equation~\eqref{weights} now gives the claimed restriction on $\chi$.

\bibliographystyle{amsplain}
\bibliography{refs}
\end{document}